\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Recent progress on the Hadamard conjecture},
  pdfauthor={Patrick Farrell}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon~#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{Recent progress on the Hadamard conjecture}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{30 December 2026}

\begin{document}
\begin{abstract}
This note summarizes progress towards the Hadamard conjecture since the
December survey by Egan, Kotsireas, London and \'O
Cath\'ain~\cite{EKLO}.

Using Kolpakov's packet construction~\cite{packets}, Young~\cite{eight}
showed that almost all multiples of eight are Hadamard orders. At
orders four times an odd number, constructing the weighing matrix
needed for the final step is equivalent to constructing the Hadamard
matrix itself, so the construction cannot help at these orders
(Section~\ref{sec:fill}). A separate lift using
conference matrices reaches a sparse set of these orders
(Section~\ref{sec:packets}).

Two other active approaches remain open. One is to construct quaternary
Hadamard matrices at half the desired order
(Section~\ref{sec:quaternary}). The other is to construct partial
Hadamard matrices and complete them, or approximate ones and repair
them (Section~\ref{sec:repair}). A proof may, of course, come from
an entirely different direction.

I hope this will help direct further work on the conjecture. I chose the
topics and wrote the summary. The mathematical details are AI written.
\end{abstract}
\maketitle

\section{Filling weighing matrices at orders \texorpdfstring{$4m$}{4m} with \texorpdfstring{$m$}{m} odd}\label{sec:fill}

The conjecture asks for a Hadamard matrix at every multiple of four.
Young's theorem does not rule out exceptions among the multiples of
eight. It says nothing about the other half of the multiples of four,
the orders $4m$ with $m$ odd.

Why can't we use the same construction at half the order? Its last step
is to fill a weighing matrix with a smaller Hadamard matrix. At order
$4m$ the only nontrivial fill has width two, and we can undo it on any
Hadamard matrix of that order.

Write $H(n)$ for the existence of a real Hadamard matrix of order $n$.
In Young's construction~\cite[Lemma~2.1]{widths} the weighing matrix
$W$ has order $tb$, entries $0,\pm1$ and $WW^{\mathsf T}=tI$. We write
$R(t,b)$ when the columns fall into $t$ labelled classes of width $b$
with one nonzero entry per class in each row.

To fill a class, multiply it on the right by a Hadamard matrix of order
$b$. The position of the nonzero entry selects a row of the smaller
matrix. Its sign tells us whether to reverse all the signs in that row.
Filling every class gives a Hadamard matrix of order $tb$.

Suppose $tb=4m$ with $t,b>1$. If $t$ were odd, $W$ would be invertible
modulo two. Yet it sends the indicator of every class to the same
all-ones vector. So $t$ is even. A Hadamard matrix of order $b>2$
requires $b$ divisible by four, which would make $tb$ divisible by
eight. This leaves $b=2$.

Now pair the columns of any Hadamard matrix of order $4m$. Replace each
pair $x,y$ by $(x+y)/2$ and $(x-y)/2$. In each row one entry of the
pair is zero and the other is a sign. This gives $R(2m,2)$, so finding
the matrix to fill is equivalent to finding the Hadamard matrix
itself~\cite[Section~1]{paired}.

A more general parity test rules out some partial matrices
(Section~\ref{sec:repair}). Choose a positive even number of columns of
a Hadamard matrix of order $4m$ with $m$ odd. If their entrywise
product is constant, we must have chosen all the columns. The same
holds for rows.

To see this, normalise the first row and column to be positive. The
binary matrix $B$ recording the minus signs has rank $4m-2$ over
$\mathbb{F}_2$, by Orrick's description of the
code~\cite[Theorem~4.3(1)]{orrick}. A constant product must be
positive, so the indicator of the chosen columns lies in the kernel of
$B$. The first coordinate vector and the all-ones vector span this
kernel. Only the latter has positive even
weight~\cite[Section~1]{paired}.

\section{Packet constructions}\label{sec:packets}

\subsection{The number of doublings}\label{sec:bounds}

How many times must we double an odd integer $q>1$ to obtain a Hadamard
order? The conjecture says twice. Recent upper bounds on the number of
doublings still depend on $q$. Here $\log^* q$ counts the binary
logarithms needed to reach two or less.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ll@{}}
\toprule
Construction & Upper bound on the number of doublings \\
\midrule
Kolpakov~\cite{packets} & $O(3^{\log^* q})$ \\
Kline~\cite{kline-log}, using Dirichlet GRH & $O(2^{\log^* q})$ \\
Young~\cite{symmetric}, even for symmetric matrices & $3\log^* q+O(1)$ \\
Jaskovic~\cite{jaskovic} & $2\log^* q+O(1)$ \\
\bottomrule
\end{tabular}
\end{center}

Kolpakov encodes a weighing matrix in a polynomial matrix called a
packet. A packet of length $a$ and width $k$ gives $R(2a,k/2)$ and
hence a Hadamard matrix of order $ka$. Since $k$ is a power of two
greater than one, only two cases give an order four times an odd
number.

\begin{itemize}
\item At width four, the length must be odd. The fill then has width
  two. Starting from length one, the packet
  rules~\cite[Section~2]{jaskovic} cannot produce width four at any
  greater odd length. Products have even length. Both ordinary and
  paired insertions have width at least eight. Taking copies changes
  only the width.
\item At width two, the length must be twice an odd number. Such a
  packet is equivalent to a binary Golay pair. Among lengths of this
  form, pairs are known only at 2, 10 and 26~\cite[Table~3]{EKLO}.
\end{itemize}

More generally, Jaskovic's count~\cite[Section~2]{jaskovic} shows that
at any fixed width these rules produce a set of lengths of density
zero.

\subsection{A fixed number of doublings}\label{sec:density}

How did Young get around this limit? He combined the weighing
matrices~\cite{widths} after constructing the packets, adding widths
while keeping the number of classes fixed. This gave $H(64m)$ for a
positive proportion of odd $m$. Farrell improved this to almost all
$m$~\cite[Section~3]{sixty-four}, and then obtained
$H(16m)$~\cite[Theorem~1]{sixteen} for almost all $m$.

Young~\cite[Theorem~1.1]{eight} brought the number of doublings down to
three. He starts with rows that use just half the classes and pairs
rows that use complementary halves. Their sum and difference each use
every class once, so the weight doubles at the same order.

For $m=nr$ with $n,r$ odd and greater than one, the final fill uses
$R(2n,4r)$ and gives order $8m$. Halving the weight would require an
odd number of classes. Halving the width would require a Hadamard
matrix of order $2r$. Section~\ref{sec:fill} rules out both.

\subsection{Lifts using conference matrices}\label{sec:lifts}

Farrell~\cite[Theorem~1]{primes} obtained $H(4P)$ for almost all primes
$P\equiv1\pmod8$. Here the packet method supplies a Hadamard matrix of
order $P-1$, a multiple of eight. A separate
lift~\cite[Lemma~4.3]{sixty-four} combines it with a conference matrix
of order $P+1$ to give order $4P$.

Paley supplies the conference matrix for every odd prime. What if we
try the same lift for general odd $m$? The difficulty depends on the
residue of $m$ modulo four.

\begin{itemize}
\item For $m\equiv1\pmod4$, a conference matrix of order $m+1$ requires
  $m$ to be a sum of two squares~\cite[Condition~2.5]{belevitch}. Such
  integers have density zero.
\item For $m\equiv3\pmod4$, we can take the conference matrix $C$ to be
  skew. Then $I+C$ is a skew Hadamard matrix of order $m+1$. Supplying
  these for every such $m$ would itself prove the Hadamard conjecture.
\end{itemize}

The first restriction alone rules out reaching almost all odd $m$ by
this lift.

\section{Quaternary matrices}\label{sec:quaternary}

Turyn's construction~\cite[Theorem~1]{turyn} doubles the order of a
quaternary Hadamard matrix to give a real one. Write $Q(v)$ for the
existence of a Hadamard matrix of order $v$ with entries in
$\{1,-1,i,-i\}$. To get $H(4m)$ this way we need $Q(2m)$.

For almost all odd $m$ we now have $Q(4m)$~\cite[Theorem~1]{quaternary}.
A signed version of Young's construction arranges the real matrix of order $8m$ in $2\times2$
blocks, each encoding one quaternary entry. The proof uses the
power-of-two case of Alp\"oge's theorem on Dirichlet
$L$-functions.

Expanding the quaternary matrix gives order $8m$, which Young already
covers for almost all $m$. To get $Q(2m)$ by the same compression we
would have to start with a real matrix of order $4m$.

A direct quaternary fill at order $2m$ also fails for odd $m$. Modulo
$1+i$ all four roots of unity become one. Orthogonality then forces any
filling block of width greater than one to have even width. That leaves
an odd number of classes, so the argument in Section~\ref{sec:fill}
rules out a nontrivial fill~\cite[Section~6]{quaternary}. Bailera,
Borges and Rif\`a~\cite{circulant} also ruled out circulant matrices
for odd $m>1$. Other arrangements of blocks remain open.

\section{Repair and completion}\label{sec:repair}

\subsection{Repairing a sign matrix}\label{sec:sign}

At every order $n\ge12$ divisible by four, we can repair a sign matrix
if its Gram error is below $16n$. The best general construction gives
an error about $n$ times that large.

Gram error measures how far the rows are from orthogonal. It is the sum
of their squared inner products over all ordered pairs of distinct
rows. Truncating a slightly larger Hadamard matrix to order $n$ gives
error $n^{2+o(1)}$~\cite[Theorem~6.2]{levels}.

Could we simply raise the threshold?
Henriksson~\cite[Question~10.2]{robust} asked how small the error must
be to guarantee repair with a bounded number of changes.
Farrell~\cite[Theorem~1.1]{threshold} showed that below $16n$, changing
at most two entries suffices. At $16n$, examples at infinitely many
orders require at least $n$ changes. In these examples each row has
exactly one nonorthogonal partner. Any repair that flips one sign at a
time must raise the error to at least $2n^2+32$~\cite[Theorems~2.1
and~2.3]{levels}. So a search that flips one sign only when the error
decreases will fail on these examples.\footnote{For other examples of
local search getting stuck, see Mark~\cite{Mark} and the paper
contributed by Banica~\cite{stalls}. Kline's recovery
algorithms~\cite{recovery} start from a corrupted Hadamard matrix, so
they already assume that one exists.}

\subsection{Completing a partial array}\label{sec:completion}

One way to repair these examples would be to keep one row from each
pair and replace the rest. The rows we keep are mutually orthogonal.
Can we complete them to a Hadamard matrix? At orders 32 and 36 there
are examples where every choice fails~\cite[Theorem~4.4]{levels}.

What if we start with almost all the rows we need? At $n\equiv4\pmod8$
with $n>4$, even four rows can prevent completion if their entrywise
product is constant (Section~\ref{sec:fill}).

Young~\cite[Theorem~1]{partial} constructed arrays missing $O(n^{3/4})$
rows. Kline~\cite[Theorem~1]{deficit} reduced the number to at most
$n^{2/3}(\log n)^\epsilon$ for every fixed $\epsilon>0$ and all
sufficiently large multiples of four. Yet his two-block arrays are
maximal. We cannot add even one more row.

Can we delete a few rows and put back more than we took out? For
Kline's arrays at sufficiently large $n\equiv4\pmod8$, the number we
must delete before we can gain even one row grows with $n$.\footnote{In
Kline's Theorem~3~\cite{deficit}, the first prime $P$ in the
construction satisfies $P\ge n^{1/3}(\log n)^{-\epsilon}$. After
deleting any $k\le P^{1/4}/4$ rows, we cannot add $k+1$ rows while
keeping all the rows mutually orthogonal.}

Young's two-block construction itself leaves at least
$(2n)^{2/3}-O(n^{1/3})$ rows missing before any further
additions~\cite[Theorem~1]{deficit}, \cite[Theorem~3]{sizes}. How close
other constructions can come to $n$ rows remains open.

\section{Other constructions}\label{sec:other}

Classical constructions such as Paley's give orders four times an odd
number directly. The families counted by de Launey and
Gordon~\cite[Theorem~3.5]{classical} have density zero even after
taking products. T-sequences and base sequences also give Hadamard
matrices directly~\cite[Section~4]{EKLO}, but outside infinite families
at special lengths they have been found only by computer search.

\section{Open questions}\label{sec:questions}

Let $n=4m$ with $m$ odd. Can we do any of the following for a positive
proportion of odd $m$?

\begin{itemize}
\item Construct a sign matrix of order $n$ with Gram error $O(n)$?
\item Construct mutually orthogonal sign rows of length $n$ with fewer
  than $(2n)^{2/3}$ rows missing?
\item Construct a quaternary Hadamard matrix of order $2m$?
\end{itemize}

Can we replace the conference matrix in Section~\ref{sec:lifts} with
something we can construct for almost all odd $m$ and still obtain
$H(4m)$?


\begin{thebibliography}{99}
\bibitem{threshold}
P.~Farrell, Sign matrices with Gram error below $16n$ are within
two entries of a Hadamard matrix. \hexagon{2612.11970v1}.
\end{thebibliography}
\end{document}